\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem,booktabs,microtype}
\usepackage{xcolor}
\definecolor{linkblue}{RGB}{22,63,107}
\usepackage[colorlinks=true,allcolors=linkblue,bookmarksnumbered=true]{hyperref}
\hypersetup{
  pdftitle={Uniform direct sum fails for total Boolean functions in randomized communication},
  pdfauthor={Shiwei Chen},
  pdfsubject={Two-party communication complexity},
  pdfkeywords={direct sum, direct product, internal information, total Boolean functions}}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\E}{\mathbb E}
\newcommand{\F}{\mathbb F_2}
\newcommand{\IC}{\mathrm{IC}}
\newcommand{\Int}{\mathrm{int}}
\newcommand{\Ext}{\mathrm{ext}}
\newcommand{\TV}{\mathrm{TV}}
\newcommand{\CC}{\mathrm{CC}}
\newcommand{\Unif}{\mathrm{Unif}}
\newcommand{\err}{\mathrm{err}}
\newcommand{\cX}{\mathcal X}
\newcommand{\cY}{\mathcal Y}
\newcommand{\cA}{\mathcal A}
\newcommand{\cB}{\mathcal B}
\newcommand{\cT}{\mathcal T}
\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:#1}}
\setlist{leftmargin=*,itemsep=3pt,topsep=5pt}
\title{\bfseries\LARGE Uniform direct sum fails for total Boolean functions\\
in randomized communication}
\author{Shiwei Chen\\[3pt]
  \small Nanjing Tech University, Nanjing 211816, China\\
  \small \href{mailto:zabc@njtech.edu.cn}{\texttt{zabc@njtech.edu.cn}}
  \quad \href{https://orcid.org/0009-0001-2523-700X}{ORCID 0009-0001-2523-700X}}
\date{\normalsize December 20, 2026}
\begin{document}
\maketitle

\begin{abstract}
\normalsize
We construct finite total Boolean functions for which solving a block of
instances costs an asymptotically vanishing fraction of the block length
times the randomized cost of one instance. For large powers of two $k$,
one copy requires $\Omega(k^{3/2}/\log^2 k)$ bits at error $1/3$, while
$N=2^{4k}$ copies require $O(Nk\log k)$ bits with probability $1-o(1)$
of getting every bit right on each input vector. The bit cap holds on
every execution. This also rules out a strong direct product with two
universal constants, even with a function-dependent onset. A second
construction separates randomized communication from prior-free internal
information by a superlinear gap. We encode a vector of pointer answers
as a table address. A short protocol for the resulting Boolean test would
reveal short local lists containing the address. In the other direction,
a test at the first level where the pointer tables differ limits the
expected number of repairs even on inputs outside the hard distribution.
We give a finite simulation bound and show why zero-error information
behaves differently for these functions.
\end{abstract}

\section{The uniform question}\label{sec:intro}

Can a single constant $c>0$ make
\begin{equation}\label{eq:uniform}
 R_{1/3}(f^N)\ \ge\ cN R_{1/3}(f)
\end{equation}
hold for every finite total Boolean function $f$ and every $N\ge1$?
The answer is negative even if one requires the block protocol to
produce the entire vector with vanishing error.

\paragraph{Model.}
Alice and Bob have unrestricted interaction, free public randomness,
independent private randomness and unlimited local computation.
Communication $\CC(\Pi)$ is the maximum number of bits sent on
\emph{any} input and coin outcome. The next speaker and termination
are determined by the public seed and transcript. Bob outputs the
answer. For $f\colon\cX\times\cY\to\{0,1\}$ and
$v=((x_i,y_i))_{i=1}^N$, put $f^N(v)=(f(x_i,y_i))_{i=1}^N$.
Then $R_\epsilon(f^N)$ is the minimum cap of a protocol satisfying
\[
 \err_{\max}(\Pi)=
 \max_{v\in(\cX\times\cY)^N}\Pr[\Pi(v)\ne f^N(v)]\le\epsilon .
\]
The maximum is outside the probability. Inputs may be chosen jointly
and arbitrarily. All logarithms are binary unless denoted by $\ln$.

\begin{theorem}[Whole-vector direct sum]\label{thm:main}
For all sufficiently large powers of two $k$ there is an explicit finite
total Boolean function $f_k\colon\cX_k\times\cY_k\to\{0,1\}$ such that,
for $N=2^{4k}$,
\begin{equation}\label{eq:main}
 R_{1/3}(f_k)=\Omega(k^{3/2}/\log^2 k),\qquad
 R_{\epsilon_k}(f_k^N)\le (10^4k\log k+2)N,
\end{equation}
where $\epsilon_k=(2k+1)2^{-28k}+2^{-k}+256k^4\,2^{-2k}=o(1)$.
The block bound uses a single public-coin protocol for all input vectors.
\end{theorem}

In particular $R_{\epsilon_k}(f_k^N)/(N R_{1/3}(f_k))=
O(\log^3 k/\sqrt{k})\to0$, disproving \eqref{eq:uniform}.
This is a statement about communication. The input lengths, number of
rounds, public tapes and local computations can be very large. The result
is compatible with a loss of a factor $\log(2+N)$ in \eqref{eq:uniform}.

A uniform strong direct product would give constants $a,b>0$ such
that for each $f$, for all sufficiently large $n'$ (possibly depending
on $f$), every protocol of cost below $a n'R_{1/3}(f)$ has some
input vector on which its success probability is at most $2^{-bn'}$.

\begin{corollary}[Strong direct product]\label{thm:product}
Put $N_0=2^{4k}$ and $b_k=-2\log(1-\epsilon_k)/N_0$.
For every sufficiently large $k$ as above and every $n'\ge N_0$, there
is a protocol of cost at most $2(10^4k\log k+2)n'$ with success
probability at least $2^{-b_k n'}$ on the entire vector for every input.
Since $b_k\to0$, no such pair $a,b$ exists.
\end{corollary}

\paragraph{Information.}
For a joint input law $W$ on the two full inputs $(A,B)$, public seed
$Z$ and transcript $M$, write
\begin{align*}
 \IC_W^\Int(\Pi)&=I(A;M\mid B,Z)+I(B;M\mid A,Z),\\
 \IC_W^\Ext(\Pi)&=I(A,B;M\mid Z),&
 \IC^\Int_\epsilon(f)&=
 \inf_{\Pi:\,\err_{\max}(\Pi)\le\epsilon}\ \sup_W\IC_W^\Int(\Pi).
\end{align*}
The protocol in the infimum must work on every input. We write
$\IC_0(f)=\IC^\Int_0(f)$ and allow almost surely terminating
zero-error protocols with countably many finite transcripts as well.
Let $h_2(d)=-d\log d-(1-d)\log(1-d)$ for $0<d<1$.

\begin{theorem}[Prior-free internal information]\label{thm:abort}
For sufficiently large powers of two $t$ and $k=t^4$, a second explicit
finite total Boolean function $F_t$ satisfies
\[
 R_{1/3}(F_t)=\Omega(k^{9/8}/\log^2 k).
\]
One protocol $\Pi_t$ has $\err_{\max}(\Pi_t)\le4/t$ and
$\sup_W\IC_W^\Int(\Pi_t)\le5k$. Moreover, for each such $t$ and
all sufficiently large $N$ there is a public-coin protocol using at
most $(5k+1)N$ bits with success probability strictly greater than
$2^{-N h_2(6/t)}$ on every input to $F_t^N$.
\end{theorem}

Thus $R_{1/3}(f)=O(1+\IC^\Int_{1/3}(f))$ fails uniformly over finite
total Boolean functions. The bound holds for one protocol before
taking the supremum, so reversing the optimization order or relaxing
the error constraint to average error under each prior retains the
information upper bound. Requiring both parties to agree adds at most
one bit per coordinate by transmitting Bob's answer and can only
increase the single-copy communication lower bound. The ideal
protocols used for the information bounds already give shared answers.

\begin{theorem}[External information and zero error]\label{thm:limits}
There is an explicit law $W$ on inputs of $F_t$ for which
\[
 \IC_W^\Int(\Pi_t)=0,\qquad
 \IC_W^\Ext(\Pi_t)\ge 2^k(\log k)/t .
\]
For $f_k$ of Theorem~\ref{thm:main}, with tree depth $n=2^k$,
one prior gives every globally zero-error protocol internal cost at
least $k^{\,n-2}\log k-1$. In particular $\IC_0(f_k)\ge k^{\,n-2}\log k-1$.
\end{theorem}

The first assertion concerns this particular protocol. The minimum
external cost over all bounded-error protocols for $F_t$ remains open
here. The second explains the distinction between
\eqref{eq:uniform} and the following question, also left open. Does
there exist $c>0$ such that for every \emph{fixed} finite total Boolean
$f$,
\begin{equation}\label{eq:fixed}
 \liminf_{N\to\infty} R_{1/3}(f^N)/N \ \ge\ c R_{1/3}(f)\,?
\end{equation}
In Theorem~\ref{thm:main} the function varies with the block length.

\subsection{Background and proof strategy}

Ganor, Kol and Raz first separated information and communication
for a game \cite{GKR14}, then for a partial Boolean function under a
specified distribution \cite{GKR15}. Their hidden-layers construction
\cite{GKR16} achieves small zero-error external information for every
prior on a search problem. A total extension preserves a gap measured
on the original distribution. Controlling the protocol on new pairs
requires an additional argument. Similarly, selecting a canonical bit
from a search problem may invalidate a protocol free to choose among
many answers.

Rao and Sinha \cite{RS} give a total pointer function with an
exponential gap under a special law. We use their law, fixed-branch
search and idea of following noisy pointers. See also Anshu, Touchette,
Yao and Yu \cite{ATYY} for a distributional quantum comparison.
Our totalization belongs to the XOR lookup framework of Anshu et
al.~\cite[Definitions 20--21]{Lookup}. Their Theorem 6 extracts a
protocol for one base copy with losses depending on the address
length. Here we need to recover most of a growing address.
Mergen \cite{MergenLift} has announced a planted-table construction
for external information under a correlated law. The all-input
guarantee and the information measure are important distinctions.

The public versus private randomness issue in direct sum is discussed
by Pankratov \cite[Section 8.3.4]{Pankratov}. Our one-copy lower bound
uses the embedding and prediction method of Barak, Braverman, Chen and
Rao \cite{BBCR}. For the block upper bound we use public sampling in the
spirit of Braverman and Rao \cite{BR}. Their amortization result allows
an error bound for each coordinate. Braverman \cite{Bra15,Bra17}
developed prior-free information and interactive compression, including
amortization for a fixed protocol. See also Padda and Touchette
\cite{PT} on prior-free simulation. We need a quantitative bound at a
specified block length while the protocol and its error both vary with
$k$. We prove both simulations below.

The direct product results of Jain and Yao \cite{JY} use the smooth
rectangle bound, and those of Jain, Pereszl\'enyi and Yao \cite{JPY}
have a round parameter. Braverman, Rao, Weinstein and Yehudayoff
\cite{BRWY} obtain exponential decay at weaker unrestricted
communication scales. Iyer and Rao \cite{IR} study XOR advantage.
Mergen \cite{MergenDP} announces an exponent formulation and special
cases. In a different direction, Blais and Brody \cite[Corollary 4]{BB}
use the lifting theorem of G\"o\"os, Pitassi and Watson \cite{GPW}
to exhibit total functions with an extra logarithmic cost over a range
of block lengths. That existential result is consistent with savings
for other functions.

Braverman, Garg, Pankratov and Weinstein \cite{BGPW} computed the
zero-error internal and external information costs of AND. Braverman
and Minzer \cite{BM} give further separations involving external
information. Sherstov's information direct sum theorem
\cite[Theorem 1.1]{Sherstov} compares global-error information with
$N$ times information at tolerance $\epsilon/N$. Suruga
\cite{SurugaA,SurugaB} studies global error for fixed tasks, including
a converse with a task-dependent exponent. We return to this distinction
in Section~\ref{sec:limits}. The only specialized theorem needed in our
proofs is the published pointer lower bound \cite[Theorem 1.2]{RS}.

\paragraph{How the two bounds fit together.}
In Section~\ref{sec:construction} the correct cell must equal a
singleton indexed by the two base inputs. A random bilinear form
checks this condition cheaply even when the base pair is invalid.
Section~\ref{sec:lower} shows that distinguishing a planted cell from
uniform tables forces one party to learn enough about the true cell
to list its address among few possibilities. Fresh coordinate tests
then recover an approximate address. For the reverse direction, the
difficulty is that an invalid input can force many interruptions in a
noisy walk. Section~\ref{sec:diagnose} permits a repair only when a
specific earlier turn can explain the interruption. This bounds the
mean cost on arbitrary inputs. Section~\ref{sec:block} turns the mean
bound into a cap by coding whole columns of messages. The shorter
address in Section~\ref{sec:companion} permits a simpler stopping rule.

\section{A pointer law and two total functions}\label{sec:construction}

\subsection{Pointers and witnesses}

Let $k$ be a power of two, $\Sigma=\mathbb Z/k\mathbb Z$ and
$n=2^k$. A single tree has internal vertices $\Sigma^{<n}$ and leaves
$\Sigma^n$. Alice has labels $X\colon\Sigma^{<n}\to\Sigma$ and bits
$A_0\colon\Sigma^n\to\{0,1\}$. Bob has $Y,B_0$ of the same types.
From the root, at a vertex $v$ follow the child $X(v)+Y(v)$ in
$\Sigma$. At the resulting leaf $z$ the pointer bit is
$A_0(z)\oplus B_0(z)$. Call this bit $\beta(x,y)$, where $x,y$
denote the two local tree inputs.

A level $j\in\{0,\ldots,n-1\}$ and bit $\beta$ form a \emph{witness}
if the following hold.
\begin{enumerate}[label=(\roman*)]
\item All pointer labels at levels strictly less than $j$ agree.
\item For \emph{every} vertex $v$ of length $j$, below and including
the child $v(X(v)+Y(v))$ all internal labels agree, and every leaf
has XOR $\beta$.
\end{enumerate}
Here juxtaposition appends a letter. In (ii) the choice of $v$ is
arbitrary, as is the suffix after the designated child. In particular
the exact path returns $\beta$, so multiple witnesses give the same bit.

We use the distribution $q$ of Rao and Sinha
\cite[Figure 1, Section 3.1]{RS}, identifying their letter $k$ with
zero. First draw $J$ uniformly from the $n$ levels and independently
draw a fair bit $\beta$. Conditional on these choices, sample uniformly
among inputs with this witness. At each earlier vertex the common
symbol is uniform. The pairs at level $J$ are independent uniform
pairs, since each assignment constrains the same number of descendants.
Given these pairs, entries in unselected subtrees are free independent
uniform variables. In selected subtrees the only constraints are the
indicated agreements and leaf XORs. Write $S_0$ for the set of pairs
having a witness, the full support of $q$.

\paragraph{Pointer lower bound \cite[Theorem 1.2]{RS}.}
For all sufficiently large $k$, every protocol of cost at most
$k/64^3$ has error at least $3/8$ under $q$. Indeed their depth
threshold is $\alpha^3\min\{k,\log n\}$ and the error bound is
$1/2-8\alpha$. Take $\alpha=1/64$. The protocols to which we apply
this result give a shared bit.

\subsection{A raw pass and a high-mass restriction}

Fix audit probability $p$ and replacement probability $\eta$. At each
visited internal vertex, let $u,v$ be Alice's and Bob's true symbols.
The following pass uses fresh coins at each step.
\begin{enumerate}
\item With public probability $p$, Alice sends $u$ and Bob returns
$[u\ne v]$. If the flag is one, interrupt the pass at this level.
Otherwise take child $2u\bmod k$.
\item Without an audit, each party sends its own symbol, replacing
it with an independent uniform letter with private probability $\eta$.
Alice sends first. Bob ignores her current message when sampling.
Take the sum of the two sent symbols.
\end{enumerate}
At a leaf the parties exchange bits and take their XOR. Both know
the path and whether the pass was interrupted.

For a fixed tree pair define
\[
 J_*=\min\{j:\ \exists w\in\Sigma^j,\ X(w)\ne Y(w)\},
 \qquad \min\varnothing=\infty .
\]
Set $p=\eta=1/k$ and $\delta=2^{-32k}$. Define $S_*$ by requiring
$J_*<\infty$, a witness at $J_*$, and
\begin{equation}\label{eq:cut}
 \Pr[\text{a raw pass completes and returns a wrong bit}]\le\delta .
\end{equation}
This is an unconditional probability over the pass on the given
input. Membership is a finite rational test, including all interrupted
outcomes in the sample space.

\begin{lemma}\label{lem:mass}
The discarded mass satisfies
\[
 q(S_*^c)\le \frac{1}{n(k-1)}+\frac{k^3}{n}
           +\delta^{-1}\exp(-k^2/2)=o(1/k).
\]
Consequently $q^{\otimes k}(S_*^k)=1-o(1)$.
\end{lemma}
\begin{proof}
At level $J=j$ the probability of agreement everywhere is
$k^{-k^j}$. Since $k^j\ge j+1$, averaging this loss costs at most
$1/(n(k-1))$. Otherwise $J_*=J$. Also discard the last $k^3$
possible choices of $J$.

A wrong completion must have taken an unselected child at $J$.
Conditional on the generating witness, the level-$J$ tables and the
history through that turn, each newly visited pointer pair is fresh
and uniform in the unselected subtree. The chance of surviving each
further level is $1-p(1-1/k)$. There are at least $k^3$ such levels,
so the probability of survival is at most $\exp(-k^2/2)$.
On the joint space of witnesses and inputs, multiply the conditional
wrong-completion probability of the fixed input by the indicator that
the witness survived both discards. Its mean is at most this same
bound. Markov's inequality at $\delta$ proves the estimate, since any
surviving witness with \eqref{eq:cut} suffices for membership. This
calculation precedes conditioning on membership. A union bound gives
the product assertion.
\end{proof}

\subsection{Singleton lookup}

Now $x,y$ denote tuples of $m$ local tree inputs, with respective
name sets $\cA,\cB$. Let $a(x,y)=(\beta(x_i,y_i))_{i=1}^m$.
We use the following two choices. In the last row $t$ is a power of two.
\begin{center}
\begin{tabular}{@{}lcccc@{}}
\toprule
Function & Branching $k$ & Trees $m$ & Valid pairs $S$ & Pass $p=\eta$\\
\midrule
$f_k$ & $k$ & $k$ & $S_*^k$ & $1/k$\\
$F_t$ & $t^4$ & $t$ & $S_0^t$ & $1/t^2$\\
\bottomrule
\end{tabular}
\end{center}
Let $\cT=\{0,1\}^m$ and $G=\F^S$ with the coordinates of $S$
ordered lexicographically. Alice has $(x,U)\in\cA\times G^{\cT}$
and Bob has $(y,V)\in\cB\times G^{\cT}$. With $e_{(x,y)}$ the
unit vector at $(x,y)$, define in either case
\begin{equation}\label{eq:lookup}
 f((x,U),(y,V))=
 \begin{cases}
  [U_{a(x,y)}+V_{a(x,y)}=e_{(x,y)}], &(x,y)\in S,\\
  0,&(x,y)\notin S .
 \end{cases}
\end{equation}
The sets $\cX_k,\cY_k$ in Theorem~\ref{thm:main} are the two
displayed local domains for the first row. Every table entry is free.
All names and tables have fixed binary encodings using every bit string
of the prescribed lengths. Thus \emph{invalid} only means a pair outside
$S$ and imposes no promise. Public enumeration of $S$ does not tell
either party whether the actual pair belongs to $S$.

\begin{lemma}[Cell test]\label{lem:cell}
For any shared candidate address $a$, the predicate
$[(x,y)\in S,\ U_a+V_a=e_{(x,y)}]$ can be checked with perfect
completeness and soundness error at most $(3/4)^s$ in $4s$ bits.
This holds conditionally on any history selecting the address.
\end{lemma}
\begin{proof}
Extend a vector on $S$ by zeros to a matrix on $\cA\times\cB$,
denoting the extension by a tilde. Form conceptually
\[
 M=\widetilde U_a+\widetilde V_a+E_{xy}
\]
over $\F$, with a one in position $(x,y)$ in $E_{xy}$ and zeros
elsewhere. Off $S$ the entry $M_{xy}$ is always one.
For independent uniform public binary vectors $r,s'$ on the two name
sets, Alice sends $r^\top\widetilde U_a s'$ and $r_x$, and Bob sends
$r^\top\widetilde V_a s'$ and $s'_y$. Both can compute $r^\top M s'$.
If $M$ has rank $h>0$, then $Ms'$ is nonzero with probability
$1-2^{-h}$, after which the final parity is fair. Thus detection has
probability $(1-2^{-h})/2\ge1/4$. Reject upon any detection in $s$
fresh trials. The zero matrix always passes.
\end{proof}

Taking $s=128k$ gives error at most $\delta$ since $(3/4)^4<1/2$.
The product $r_x s'_y$ is essential to this particular test. Separate
row and column parity checks would miss a residual supported on all
four corners of a rectangle.

\section{One copy forces approximate address recovery}\label{sec:lower}

We prove a common lower bound for the two rows of the table,
\begin{equation}\label{eq:commonlower}
 R_{1/3}(f)=\Omega\left(\frac{k\sqrt m}{\log^2 k}\right).
\end{equation}
We use $\TV(P,Q)=\frac12\sum_z|P(z)-Q(z)|$ and divergence
$D(P\Vert Q)=\sum_z P(z)\log(P(z)/Q(z))$. We recall the elementary
estimate $D(P\Vert Q)\ge2\TV(P,Q)^2$. Group the outcomes into
$\{P>Q\}$ and its complement. The log-sum inequality (convexity
of $u\log u$) decreases divergence under grouping, and the difference
in the first masses is $\TV(P,Q)$. At fixed second parameter the
binary divergence has minimum zero at equality and second derivative
$1/(u(1-u)\ln 2)\ge4$ in the first parameter. Taylor's inequality
and limits at the endpoints give the estimate.

\subsection{Uniform tables and one planted cell}

Amplify a protocol for \eqref{eq:lookup} to pointwise error
$\rho=1/1000$ by independent repetition and majority, and append
Bob's answer as a message. A constant number of repetitions suffices,
for instance by the variance bound for the fraction of errors with
mean at most $1/3$. Denote the new depth by
$C_0=O(R_{1/3}(f)+1)$, starting with an optimal protocol.
Expose its public and private tapes as a seed $Z_0$ for this
reduction. The original local strategies continue to use only their
prescribed tapes. Equivalently, the seed specifies a deterministic
tree on the finite input sets.

\begin{lemma}[Local lists]\label{lem:lists}
Fix any $(x,y)\in S$. Run the amplified protocol with independent
uniform tables. From the seed, transcript and its own name, each party
can compute a list of at most $8000(C_0+1)$ addresses. With probability
at least $0.99$ their union contains $a(x,y)$ for sufficiently large $k$.
\end{lemma}
\begin{proof}
Write $a=a(x,y)$, $w=e_{(x,y)}$ and $g=|G|$. Call the independent
table law the null law, and condition it on $U_a+V_a=w$ to obtain
the planted law. This event has null probability $1/g$. Let
$\nu_0,\nu_1$ be the two laws of $(Z_0,\tau)$, where $\tau$ is the
transcript including the answer. The one-answer probabilities are at
most $\rho+1/g$ and at least $1-\rho$, respectively. Hence
\begin{equation}\label{eq:transcripttv}
 \TV(\nu_0,\nu_1)\ge 1-2\rho-1/g .
\end{equation}
This comparison averages over the original seed.

At a fixed seed and null-positive leaf the compatible tables form a
rectangle $\mathcal U\times\mathcal V$. Each constraint along the
path restricts exactly one party. Each owner can enumerate its side
by checking its own messages along the given path. The null posterior
is uniform on the rectangle. For each address $i$ let $P_i,Q_i$
be the cell marginals of the two sides and $d_i,e_i$ their respective
distances in total variation from the uniform law on $G$. Bayes' rule
gives the likelihood ratio
\begin{equation}\label{eq:clip}
 L=\frac{d\nu_1}{d\nu_0}
   =g\sum_{z\in G}P_a(z)Q_a(z+w)
   \ \ge\ 1-d_a-e_a .
\end{equation}
Indeed $L$ is the uniform mean of the product of $gP_a(z)$ and
$gQ_a(z+w)$. Truncate each factor at one. Their means become $1-d_a$
and $1-e_a$, and their product can only decrease. Now use
$uv\ge u+v-1$ on $[0,1]^2$. On $\max(d_a,e_a)<1/4$ we have
$\min(1,L)\ge1/2$. As $\E_{\nu_0}\min(1,L)=1-\TV(\nu_0,\nu_1)$,
this event has null probability at most $4\rho+2/g$.

Each owner lists all addresses whose own distance is at least $1/4$.
Every listed marginal has entropy deficit at least $1/8$ bit by the
divergence estimate. By entropy subadditivity,
\begin{align*}
 \sum_{i\in\cT}\big(2\log g-H(P_i)-H(Q_i)\big)
 &\le 2|\cT|\log g-\log|\mathcal U|-\log|\mathcal V|\\
 &=-\log \Pr_0[\tau\mid Z_0,x,y].
\end{align*}
The mean of the last quantity is at most $C_0$ by the leaf count
at each seed. Thus the expected combined length is at most $8C_0$.
Empty either list exceeding $8000(C_0+1)$. The probability that any
list is emptied is less than $1/1000$ by Markov's inequality for the
combined length. This and $4\rho+2/g$ sum to less than $1/100$ for
large $k$. Indeed the balanced pointer bit and Lemma~\ref{lem:mass}
give at least two pairs in the one-tree support of either row, so
$g$ tends to infinity.
\end{proof}

\subsection{Testing fresh positions}

If $C_0>k^2$, \eqref{eq:commonlower} follows already. Suppose
$C_0\le k^2$. Run the null experiment on a vector of base pairs of
law $q^{\otimes m}$. Its probability of lying outside $S$ is $o(1)$
by Lemma~\ref{lem:mass} for $f_k$ and zero for $F_t$. Use the original
product law throughout. The auxiliary uniform tables may be publicly
generated, but their values are excluded from $Z_0$ and from the
posterior constraints of Lemma~\ref{lem:lists}. The original protocol
also ignores the other party's auxiliary table.

After forming the lists, sample $s=\ceil{1000\log k}$ public
positions independently and uniformly with replacement. Conditional
on the lists and the address, the probability that any listed word
at Hamming distance at least $m/50$ agrees with the \emph{true}
address on these positions is at most
\begin{equation}\label{eq:sample}
 16000(C_0+1)(49/50)^s=o(1).
\end{equation}
For the actual tests we use the fixed-branch idea of
\cite[Section 3.2]{RS}. On the all-zero branch find the first
unequal pointer by binary search, allowing a sentinel for no
difference. A query compares the concatenated labels up to a specified
level on that branch. Alice sends the parities against $4\log k$
fresh uniform public binary vectors and Bob replies with the comparison
bit. Equal strings always compare equal. For unequal strings each
parity of the difference is fair, so the collision probability is
$k^{-4}$. This fingerprint argument will also be used below.

There are at most $k+1$ queries. At the reported level exchange both
labels, take the sum child and a zero suffix, then exchange the leaf
bits. Use a default on the sentinel. Under $q$, the labels on the
fixed branch at the generating $J$ agree with probability $1/k$.
Otherwise $J$ is the first difference there, and an exact search
gives a consistent leaf. Thus the probability that any sampled
answer is wrong is at most $s(1/k+(k+1)k^{-4})=o(1)$. This bound
uses the unconditional marginal law of the sampled coordinates.
It need not hold given the lists.

Alice sends a flag and one passing word if available. On absence
Bob does the same, with a common default if both fail. The selected
word is known from the public data and transcript. By the list lemma,
\eqref{eq:sample} and the test error, its expected fractional Hamming
error is at most $1/50+1/100+o(1)<1/20$. We have obtained a protocol
of depth
\begin{equation}\label{eq:addressdepth}
 D\le C_0+O(k\log^2 k+m)
\end{equation}
for this approximate recovery task. No transmission of the entire
lists is needed.

\subsection{From a vector to one pointer bit}

We include a proof of the square-root reduction of \cite{BBCR} at the
precision needed here. Pad the recovery transcript $T$ to $D$ bits,
and denote its independent public seed by $Z$. In this subsection
$X_i,Y_i$ denote the full local inputs of tree $i$.

\paragraph{Embedding.}
Choose $i$ publicly and uniformly and insert the given single pair of
law $q$ in that position. Publicly draw independent marginal vectors
$X_{<i}$ and $Y_{>i}$. Bob privately completes $Y_{<i}$ conditional
on $X_{<i}$, and Alice privately completes $X_{>i}$ conditional on
$Y_{>i}$. For each $i$ this reproduces $q^{\otimes m}$. Output the
$i$th bit of the recovered word. The average error is below $1/20$.

For fixed $i$, adjoin $Y_{<i}$ to the observation $T$. Conditional
independence of $Y_{<i}$ and $X_i$ given $Y_i,X_{<i},Y_{>i},Z$ gives
\[
 I(X_i;T\mid Y_i,X_{<i},Y_{>i},Z)
 \le I(X_i;T\mid Y^m,X_{<i},Z).
\]
Similarly, adjoining $X_{>i}$ gives the reverse-direction upper
bound $I(Y_i;T\mid X^m,Y_{>i},Z)$. Sum in forward and reverse order,
respectively, and average over $i$. The embedded protocol has internal
information
\begin{equation}\label{eq:embedding}
 I\le\frac{I(X^m;T\mid Y^m,Z)+I(Y^m;T\mid X^m,Z)}{m}
 \le \frac{2D}{m}.
\end{equation}
The private completions have remained private in this calculation.

\paragraph{Predictions.}
At fixed inputs and public seed, compatibility with a transcript prefix
imposes separate conditions on the two independent private tapes.
Thus at a reachable node the actual next-bit law $P$ given both inputs
and public history is computable from the sender's input and public
history alone. The receiver computes the posterior law $Q$ given its
own input and the same history under $q$. The conditional divergence
averaged over inputs and histories is the sender's contribution to the
information chain rule. The opposite contribution vanishes by the
same tape factorization.

Assign an independent public uniform threshold to each node. At that
node the sender uses $P(1)$ and the receiver $Q(1)$ to threshold
the same number. The sender's bit defines the true continuation.
The kernels use only the original public data and the bit prefix,
ignoring threshold values already used. This generates the original
transcript law. The probability of a disagreement at a reached node,
given the inputs and original history, is $|P(1)-Q(1)|$. By the
divergence estimate and Cauchy--Schwarz, the number $K$ of
disagreements on the true path satisfies
\[
 \E K\le \sum_{j=1}^D\sqrt{\E D(P_j\Vert Q_j)}
       \le\sqrt{D I}\le 2D/\sqrt m .
\]

\paragraph{Recovering the path.}
Starting from a common prefix, each party locally computes a full
tentative continuation, using the sender rule at its own nodes and
the receiver rule elsewhere. Use arbitrary defaults at impossible
local prefixes. Until the first difference their common path is true
by induction, since at each node one party is the sender. At the
first difference that sender knows the true bit. Find this position
by binary search on prefix equality, transmit the true bit and resume.
If the continuations agree, use their common leaf. Thresholds stay
assigned to their nodes on every resumption. With exact comparisons
this takes at most $K+1$ searches.

Cap the number of searches at
$\min\{D+1,\ceil{200(1+2D/\sqrt m)}\}$ and use a default on exhaustion.
By Markov's inequality the loss on the exact execution is at most
$1/200$. Use at most $1+\ceil{\log(D+1)}$ comparisons per search,
including the test for equality of the whole continuation. Each uses
$\ceil{\log(400(D+2)^2)}$ fresh fingerprint bits and a reply. A union
bound along the exact execution gives collision probability below
$1/200$. After a collision both parties can still use a common prefix
length, with a fixed convention for supplying the next bit as described
below. The protocol is capped on every execution.

For precision about the speaker order, encode a tentative path as
the sequence of pairs (speaker, bit). At the located position Alice
and Bob each send their tentative pair in a fixed order. On exact
searches the speakers coincide and the designated bit is used.
A conflicting speaker or malformed position causes a default.
Thus even inconsistent local paths cost only a constant number of
additional bits per search. At the end the output is read from the
locally reconstructed transcript. If a shared answer is desired,
Bob sends his final bit. This costs one further bit. The protocol has
distributional error below $1/3$ at worst-case depth
\[
 O\big((1+D/\sqrt m)\log^2(D+2)\big).
\]
All auxiliary random choices can be fixed by averaging under $q$
after this simulation, so exact conditional sampling or real thresholds
create no coin-model issue for the lower bound.

Since $D=O(k^2)$, the pointer lower bound implies
$D=\Omega(k\sqrt m/\log^2 k)$. The overhead in
\eqref{eq:addressdepth} divided by this scale is
\[
 O\left(\frac{\log^4 k}{\sqrt m}+
         \frac{\sqrt m\log^2 k}{k}\right)=o(1)
\]
for both $m=k$ and $m=k^{1/4}$. Undoing the constant amplification
proves \eqref{eq:commonlower} and gives the two claimed exponents.

\section{Diagnosing an interrupted pass}\label{sec:diagnose}

We turn to $f_k$, so $m=k$, $p=\eta=1/k$ and $\delta=2^{-32k}$.
The ideal protocol processes the trees in order, using one fresh raw
pass per tree. A completed pass supplies its leaf XOR. At an
interruption the protocol either obtains a corrected bit and moves
on or terminates the \emph{entire} lookup with zero. If all trees
supply bits, it uses Lemma~\ref{lem:cell} at the resulting address
with $128k$ trials. The word ideal distinguishes this possibly very
long protocol from the capped block protocol of Section~\ref{sec:block}.

\subsection{One-sided search on full levels}

An interruption at level $\ell$ proves $J_*\le\ell$. To test a
level $d$, compare the concatenated pointer tables at \emph{all}
vertices of levels $0$ through $d$ by fresh linear fingerprints.
As before, Bob sends a reply for each comparison. Use the following
trial, with $r=\log k$.
\begin{enumerate}
\item Start the binary search at $[0,\ell]$. At midpoint $d$ move
the right endpoint to $d$ on inequality, and the left endpoint to
$d+1$ on equality. Use $\ceil{\log(8(k+1))}$ fingerprint bits per
query. Denote the final candidate by $h$.
\item Test equality of the full tables at levels \emph{strictly before}
$h$ by an independent $64k$-bit fingerprint. The empty prefix always
passes. Accept $h$ on equality, and otherwise start a fresh trial.
\end{enumerate}
Make at most $64k$ trials, terminating the lookup with zero if none
accepts.

\begin{lemma}\label{lem:search}
Conditional on any fixed input and history up to an interruption,
the probability of a wrong acceptance or exhaustion is at most
$\delta$. The conditional expected number of trials is at most two,
and each uses at most $150kr$ bits for large $k$.
\end{lemma}
\begin{proof}
The right endpoint always has a genuinely unequal prefix because
equal strings never compare unequal. Thus $J_*\le h\le\ell$ even
with collisions. The at most $k+1$ comparisons find $J_*$ exactly
with probability at least $7/8$ by a union bound. This candidate
always passes validation. Any later candidate has an earlier real
difference and passes with probability $2^{-64k}$. With fresh trials
the mean is at most $8/7$ and the failure probability is at most
\[
 64k\,2^{-64k}+8^{-64k}\le\delta .
\]
The history used for conditioning excludes the fresh search coins.
Including comparison replies, the trial costs at most
$(k+1)(r+6)+64k+1\le150kr$.
\end{proof}

\subsection{Which interruptions permit continuation?}

For an accepted $h$, exchange the two true symbols at the length-$h$
prefix of the interrupted path. Write $c$ for their sum.
\begin{itemize}
\item If $h<\ell$ and the recorded child at $h$ was $c$, terminate
the entire lookup with zero.
\item In all other cases, take child $c$ at that prefix, append zeros
to reach a leaf and exchange its two bits. Use their XOR for this
tree and continue.
\end{itemize}
If the tree belongs to $S_*$ and $h=J_*$, taking $c$ at a strictly
earlier $h$ would force agreement at $\ell$. Hence a valid interruption
always permits continuation on a correct search. The new leaf is
consistent, including when $h=\ell$ or $h=n-1$.

\paragraph{Why a pathwise first difference fails.}
Consider a binary tree of depth four with Alice's labels zero, Bob's
labels one exactly at $1,01,011$, and all leaf bits zero. Level one
is a witness and $J_*=1$. At vertex $0$ the labels agree. A path can
visit $0,01,011$ and interrupt at $011$. It made a wrong turn at $0$
and took the correct sum at $01$. The first unequal vertex on its path
is $01$. Testing the turn there would wrongly terminate the lookup.
The full-level rule examines the turn at $0$ and permits correction.

\begin{lemma}[All-input bounds]\label{lem:count}
Fix all names and tables, valid or invalid. Let $H$ count interruptions
and $U_*$ count visited unaudited vertices with unequal true symbols.
Then
\begin{equation}\label{eq:counts}
 \E H\le5,\qquad p\,\E U_*=(1-p)\E H,\qquad \E U_*\le5k .
\end{equation}
The ideal protocol has pointwise error at most $(2k+1)\delta$.
\end{lemma}
\begin{proof}
At entry to any tree $J_*$ is fixed. If infinite, no interruption is
possible. With a correct search, an interruption followed by
continuation requires an audit at $J_*$ or an unaudited wrong turn
there. In the second case at least one private replacement occurred.
The vertex at that level may depend on the past, but reaching it
precedes the exposure of its coins. Including search error, we obtain
\begin{equation}\label{eq:joint}
 \Pr[\text{interrupt and continue}\mid\text{entry history}]
 \le \sigma=p+2\eta+\delta .
\end{equation}
This bounds a joint event at entry. Conditioning on interruption
itself could give a much larger continuation probability.

There is at most one interruption that terminates the task. Thus
$\E H\le1+m\sigma\le5$ for large $k$. At each potential step let
$D_j$ indicate a visit with unequal true symbols and $C_j$ the public
audit bit. With independent coins preassigned even to unused steps,
$H=\sum_jD_jC_j$ and $U_*=\sum_jD_j(1-C_j)$. The indicator $D_j$
is determined before $C_j$ is exposed. Taking expectations gives
\eqref{eq:counts}. Here we reveal only past coins, even though the
whole public seed can be sampled at the outset.

For a valid tuple the probability of some wrong completion is at
most $k\delta$ by \eqref{eq:cut} and fresh passes. Erroneous searches
cost at most $k\delta$ by Lemma~\ref{lem:search}. The fresh cell test
adds at most $\delta$. On an invalid tuple every early zero is correct,
and \emph{every} address has a false cell predicate. This remains true
if the invalid tree is last.
\end{proof}

\paragraph{A finite check of the rejection rule.}
With exact diagnosis and finite $J_*=j$, the left side of
\eqref{eq:joint} is at most
\[
 p+(1-p)(2\eta-\eta^2)(1-1/k)
       \big[1-(1-p)^{n-j-1}\big].
\]
Indeed conditional on at least one replacement the sum is uniform,
and a later interruption requires at least one subsequent audit.
For this check alone take depth two, four letters and $p=\eta=1/4$.
The largest bound is $319/1024$, attained when the root labels differ
and all three unselected children have unequal labels. Removing the
rejection permits $385/1024$ already when just the sum child has
unequal labels below an unequal root. The accompanying enumeration
checks all $4^{10}$ ordered pairs of pointer tables.

\subsection{Receiver predictions and information}\label{sec:prices}

Pad a protocol to $L$ directed message slots with predetermined
speakers and alphabets. The original public seed and transcript prefix
determine which slots are real. Use a fixed symbol and matching point
prediction in unused slots. For a real slot $j$, let $P_j$ be the
sender's conditional law given its input and public history and let
$Q_j$ be a prediction computable by the receiver from its own input
and that history. For actual message $M_j$ set
\[
 h_j=\log\frac{P_j(M_j)}{Q_j(M_j)},\qquad u_+=\max(u,0).
\]
We require $Q_j$ positive on the support of $P_j$ at reachable
histories. For fixed inputs $\E h_j$ is an average of nonnegative
divergences. The expectations here include the original public seed.

For any prior $W$, let $\mathcal H=(Z,M_{<j})$ include that full seed
and the prefix. In an Alice slot write $R_j$ for the true conditional
law of $M_j$ given $(B,\mathcal H)$. The private-tape factorization
in Section~\ref{sec:lower} shows that the conditional law given
$(A,B,\mathcal H)$ is still $P_j$. Splitting the logarithm at $R_j$
gives
\begin{equation}\label{eq:posterior}
 \E_W D(P_j\Vert Q_j)=
 I_W(A;M_j\mid B,\mathcal H)+\E_W D(R_j\Vert Q_j).
\end{equation}
Also $I_W(B;M_j\mid A,\mathcal H)=0$. Interchanging roles in Bob
slots and summing by the chain rule proves
\begin{equation}\label{eq:allpriors}
 \sup_W\IC_W^\Int(\Pi)\le
 \max_{A,B}\E\left[\sum_{j=1}^L h_j\,\middle|\, A,B\right].
\end{equation}
The same prediction rules suffice for all priors. They use the
receiver's local input.

\begin{lemma}\label{lem:budget}
The ideal protocol for $f_k$ admits dyadic laws and predictions with
\begin{equation}\label{eq:parameters}
 L\le4k2^k,\qquad |h_j|\le b=4k,\qquad
 \E\sum_{j=1}^L(h_j)_+\le B_k=10^4kr
\end{equation}
on each input, where the absolute bound holds on every supported path.
\end{lemma}
\begin{proof}
Reserve two directed slots per pointer level in each tree, one for
each party. An alphabet of size $k$ also accommodates a binary flag.
After these slots in each tree reserve the maximum search region,
correction and leaf exchange. On interruption use dummies for the
remaining levels. Fingerprints and replies have prescribed positions
in each trial, with unused comparisons padded. The final test uses
$512k$ bit slots. The directions and lengths are therefore fixed.
There are $2k2^k+O(k^3r)$ slots in total.

At noisy steps the receiver predicts the noise law centered at its
own true symbol. The two laws coincide for matching symbols, even
if the sent letters differ. For unequal symbols every probability
is at least $\eta/k$, giving $|h_j|\le\log(k/\eta)=2r$ in each
direction. This uses the privacy of the replacement coins and Bob's
independent sampling.

Set $T_0=mn=k2^k$. On audit Bob predicts Alice's letter by mixing
the point mass at his letter with a uniform draw of weight $1/T_0$.
Alice predicts the mismatch flag with probability $1/T_0$. The total
charge of matched audits is at most $-2T_0\log(1-1/T_0)\le8$, using
$-\ln(1-z)\le z/(1-z)$ and $\ln 2>1/2$. Each interrupted audit
costs $\log(kT_0^2)=2k+3r\le4k+r$ including the flag. Each individual
message costs at most $4k$.

Use uniform predictions for all real search, correction, leaf and
cell bits. Each costs one bit. A search uses at most two trials in
conditional mean by Lemma~\ref{lem:search}. Allow $4r+4$ more bits
per interruption for correction, plus the two leaf bits per tree.
Consequently \eqref{eq:counts} bounds the expected sum of positive
parts by
\[
 4r(5k)+8+5(4k+r+300kr+4r+4)+2k+512k\le B_k .
\]
All predictions are dyadic because $k$ and $T_0$ are powers of two.
\end{proof}

\section{A finite block with a worst-case cap}\label{sec:block}

We give the simulation with explicit overhead. In this section $B$
denotes a numerical bound. The original protocol uses fresh private
draws with no persistent private state, and its output is determined
by its transcript and original public seed. All kernels and predictions
are dyadic and depend only on the appropriate local input, original
seed and prefix. The alphabets have power-of-two size, using padding
if necessary.

\begin{lemma}[Finite simulation]\label{lem:simulate}
Suppose the protocol has $L$ directed slots as in
Section~\ref{sec:prices}, $|h_j|\le b$ on supported outcomes for an
integer $b\ge1$, and $\sum_j\E h_j\le B$ on every input.
For $N\ge1$, $0<\gamma<1$ and $\lambda>0$, set
\begin{align*}
 q_0&=\ceil{\sqrt N}, & S_b&=1+\ceil{Nb/q_0},\\
 A&=\ceil{\log(2L/\gamma)}+1, &
 c&=\ceil{\log(2LAS_b/\gamma)} .
\end{align*}
There is a public-coin protocol of cost at most
\begin{equation}\label{eq:cap}
 \ceil{N(B+\lambda)}+L(q_0+c+S_b+3)
\end{equation}
whose output, on every fixed vector of inputs, can be coupled to
the outputs of $N$ independent ideal runs with disagreement probability
at most
\begin{equation}\label{eq:simerr}
 \gamma+\frac{L^2 b^2}{N\lambda^2}.
\end{equation}
\end{lemma}

\begin{proof}
Process slots in order, across all $N$ coordinates at once. Consider
one slot given the intended public seeds and histories. The sender
knows the product $P$ of its $N$ message laws and the receiver knows
the product $Q$ of the $N$ predictions. Neither needs the other law.
Write $d$ for the block alphabet size.

\paragraph{Public proposals.}
Generate $Ad$ independent public pairs $(z_i,w_i)$, with $z_i$
uniform on the block alphabet and $w_i$ uniform on
$\{0,1/D_0,\ldots,(D_0-1)/D_0\}$. The power of two $D_0$ clears the
denominators of every possible $P,Q$ in this slot. Such a common
choice exists by finiteness and can be specified before the inputs.
The sender takes the first index $I$ with $w_I<P(z_I)$ and sends a
hit flag. No hit causes a default. Each proposal hits with probability
$1/d$, and hits with symbol $z$ with probability $P(z)/d$. Thus
conditional on a hit the selected symbol has law $P$, and the no-hit
probability is $(1-1/d)^{Ad}\le e^{-A}\le\gamma/(2L)$. The strict
grid inequality includes exactly $D_0P(z)$ grid points at each $z$.

\paragraph{Locating the symbol.}
Independently assign each index a public string of uniform bits long
enough for all stages. At stages $a=0,q_0,2q_0,\ldots,(S_b-1)q_0$
the receiver considers the indices
\[
 \mathcal C_a=\{i:w_i<\min(1,2^a Q(z_i))\}.
\]
The sender transmits successive bits of its index's random string to
reach prefix length $a+c$, reusing all previously sent bits. The
receiver replies with a stop bit upon finding a matching prefix in
$\mathcal C_a$, taking the first match in a fixed order. Otherwise
it requests continuation with the other bit value. Exhaustion gives
a default. No index needs to be sent.

Before any conditioning on a hit or a stop,
$\E|\mathcal C_a|=A\sum_z\min(1,2^aQ(z))\le A2^a$.
Given the proposals and the selected index when it exists, each
\emph{other} index matches its string prefix with probability
$2^{-a-c}$. Thus the probability of a hit and any false match at
any potential stage is at most
\[
 \sum_a 2^{-a-c}\E|\mathcal C_a|\le S_b A2^{-c}\le \gamma/(2L).
\]
This argument retains all proposals before the first hit, whose
conditional law is biased. It also counts potential stages before
conditioning on the stopping decision.

On a hit without false matches, let $z=z_I$. The selected index
qualifies as soon as $a\ge(\log(P(z)/Q(z)))_+$. Indeed $w_I<P(z)$
and $w_I<1$. The last stage reaches $Nb$, and the positive log ratio
is at most $Nb$. Including flags and replies the cost of the slot
is at most
\begin{equation}\label{eq:slotcost}
 \left(\log\frac{P(z)}{Q(z)}\right)_++q_0+c+S_b+3 .
\end{equation}
Stage zero covers negative log ratios.

\paragraph{Coupling and truncation.}
Fix the entire input vector. Use independent original public seeds
for its coordinates and fresh proposals and strings in each slot.
On the ideal histories take the selected symbol on a hit and draw
a fresh independent symbol of law $P$ on no hit. Always continue
this ideal process, even after a collision or a cap violation. Its
conditional transition is the product $P$, so by induction its
coordinate runs are independent with the prescribed laws. The actual
parties compute later kernels using only the intended original data
and their reconstructed histories, ignoring extra public sampling
data. Until the first failure or truncation, these histories agree
with the ideal ones. The sum of the no-hit and false-match bounds
over the ideal process is at most $\gamma$.

All stage lengths, speaker directions and flags are fixed or determined
by the compressed transcript. Use fixed local defaults for impossible
prefixes, so even an unnoticed collision defines a protocol. A public
counter halts the simulation with a default before it would exceed
\eqref{eq:cap} on any tape. To bound this last source of error we work
under the unconditional ideal law.

\paragraph{One subset of slots for the block.}
Let $h_{ij}$ be the ideal log ratio in coordinate $i$ and slot $j$,
and $T_j=\sum_i h_{ij}$. Products in \eqref{eq:slotcost} give exactly
$(T_j)_+$. In particular the total variable part is
\[
 \sum_j(T_j)_+
 =\max_{J\subseteq\{1,\ldots,L\}}\sum_i\sum_{j\in J}h_{ij}.
\]
The maximizing subset of slots is common to all coordinates.
Each $\E T_j\ge0$ by conditional divergence, and
$\sum_j\E T_j\le NB$. Independence across the ideal runs gives
$\operatorname{Var}(T_j)\le Nb^2$, even for different fixed inputs.
Consequently
\begin{align*}
 \sum_j(T_j)_+&\le NB+\sum_j|T_j-\E T_j|,\\
 \E\left(\sum_j|T_j-\E T_j|\right)^2
 &\le L\sum_j\operatorname{Var}(T_j)\le L^2Nb^2.
\end{align*}
Markov's inequality for the square bounds the probability of an
excess over $N(B+\lambda)$ by $L^2 b^2/(N\lambda^2)$. This uses no
independence across slots and no conditioning on hash success.
Adding the simulation failure probabilities proves \eqref{eq:simerr}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
The lower bound is \eqref{eq:commonlower} at $m=k$. Use
Lemmas~\ref{lem:budget} and~\ref{lem:simulate} with
$N=2^{4k}$, $B=B_k$, $b=4k$, $\lambda=1$ and $\gamma=2^{-k}$.
Then $q_0=2^{2k}$, $S_b\le2+b\sqrt N$, $A=O(k)$ and $c=O(k)$.
The overhead $L(q_0+c+S_b+3)$ is $O(k^2 2^{3k})=o(N)$, hence
the cap is at most $(B_k+2)N$ for large $k$.
The ideal error on the whole vector is at most $N(2k+1)\delta$
by Lemma~\ref{lem:count}. The total error is at most
\[
 N(2k+1)\delta+2^{-k}+\frac{(4k2^k)^2(4k)^2}{N}
 =(2k+1)2^{-28k}+2^{-k}+256k^4\,2^{-2k}.
\]
The parameters and cap are independent of the input vector.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{thm:product}]
Pad the final block with fixed inputs to get
$u=\ceil{n'/N_0}\le2n'/N_0$ blocks. Use independent public coins in
each and discard the padded answers. The cost is at most
$uN_0(B_k+2)\le2n'(B_k+2)$ and every vector succeeds with probability
at least $(1-\epsilon_k)^u\ge2^{-b_k n'}$. Given $a,b>0$, take $k$
large enough that $2(B_k+2)/R_{1/3}(f_k)<a$ and $b_k<b$. This single
function beats the proposed upper bound for every $n'\ge N_0$,
hence also beyond any function-dependent onset. For fixed $k$ the
success guarantee can decrease exponentially with $n'$.
\end{proof}

\section{Stopping at the first audited mismatch}\label{sec:companion}

For $F_t$ let $t=2^r\ge16$, $m=t$, $k=t^4$, $n=2^k$ and
$p=\eta=t^{-2}$. The support is now $S_0^t$. The simpler protocol
$\Pi_t$ makes one raw pass per tree and ends the entire task with
zero at the first interruption. If all passes finish, it tests the
address by Lemma~\ref{lem:cell} with $4r$ trials, costing $16r$ bits
with error at most $1/t$.

\begin{proof}[Proof of Theorem~\ref{thm:abort}]
The lower bound follows from \eqref{eq:commonlower} with $m=k^{1/4}$.
Fix one witness per tree on a valid tuple. At each of these $m$
designated levels require no audit and no private replacement in either
direction. Before that level all labels agree. At the level itself
the sum child is taken, and arbitrary later turns remain in its
selected subtree. Thus all passes finish correctly on this event,
whose complement has probability at most $m(p+2\eta)$. Including
the fresh test gives error at most $4/t$. Off $S_0^t$ an early zero
is correct and the test at every address has error at most $1/t$.

Use the predictors of Section~\ref{sec:prices} with $T_0=t2^k$.
The stopped count identity in \eqref{eq:counts} still applies, with
$H\le1$ pathwise. Thus $\E U_*\le(1-p)/p$ for every input.
The noise law centered at $u$ is
$P_u=(1-\eta)\delta_u+\eta\,\Unif(\Sigma)$, where $\delta_u$ denotes
point mass. For $u\ne v$,
\[
 D(P_u\Vert P_v)=(1-\eta)\log(1+k(1-\eta)/\eta)
 \le\log(k/\eta)=6r .
\]
A matched pair has zero noisy divergence. Both directions together
cost at most $12rt^2$ in expectation. Matching audits together cost
at most eight, while the sole possible interrupted audit costs
$\log(kT_0^2)=2k+6r$. The leaves use at most $2t$ bits.
Even allowing an addressed test of cost up to $260(r+2)+2$ in place
of $16r$, the uniform bound is
\begin{equation}\label{eq:five}
 \sum_j\E h_j
 \le 12rt^2+8+2k+6r+2t+260(r+2)+2\le5k .
\end{equation}
Indeed $12r\le t^2$ and $6r+2t+260(r+2)+10\le t^4$ hold at $r=4$
and persist when $r$ increases by one and $t$ doubles. By
\eqref{eq:allpriors} this proves the asserted bound simultaneously
for every prior, including priors correlating names and tables.

For fixed $t$ the padded slot count and the absolute bound on the log
ratios are finite. Use Lemma~\ref{lem:simulate} with $B=5k$,
$\lambda=1/2$ and $\gamma=1/(2t)$. The overhead is $o_t(N)$ as
$N\to\infty$. Thus for all sufficiently large $N$ the cap is at most
$(5k+1)N$ and the coupling loss at most $1/t$. Every coordinate
has error at most $5/t$ on every vector.

Let $H'$ count all errors in this output, including any defaults.
Flip each output independently with fresh probability $d=6/t<1/2$.
Conditional on the error pattern the probability of complete success
is $(1-d)^N(d/(1-d))^{H'}$. By convexity and strict decrease,
\begin{align*}
 \Pr[\text{all correct after flips}]
 &\ge (1-d)^N\left(\frac{d}{1-d}\right)^{\E H'}\\
 &> (1-d)^N\left(\frac{d}{1-d}\right)^{Nd}
 =2^{-Nh_2(d)} ,
\end{align*}
since $\E H'\le5N/t<Nd$. All simulation errors entered the mean
before flipping. There is no subsequent subtraction from an
exponentially small success bound.
\end{proof}

This independently disproves the uniform strong direct product
statement. For any $a,b>0$ choose $t$ large enough that
$(5k+3)/R_{1/3}(F_t)<a$ and $h_2(6/t)<b$, and then use every
sufficiently large $N$. This argument alone gives no constant
lower bound on the probability of joint success as $N$ grows.

\section{External information and zero-error rectangles}\label{sec:limits}

\begin{proof}[Proof of Theorem~\ref{thm:limits}, external information]
Choose independent uniform letters $L_{i,j}$ for every tree $i$ and
depth $j<n$. At every vertex of level $j$ in tree $i$, put this same
letter on both sides. Use zero tables and zero Alice leaf bits. Bob's
bit at a leaf $z$ is the parity of its first letter XOR the parity of
its last letter. For a proposed witness $j<n-1$ the last letter is free
among consistent leaves. At $j=n-1$ the selected last letter is constant
across parents and the first letter is free. In both cases the leaf
XORs vary, so every tuple is invalid.

No interruption occurs, and the transcript given the public seed
contains the letters $L_{i,j}$ at all audit positions. Those positions
are independent of the letters. Conditional on the seed the revealed
subvector has entropy equal to its length times $\log k$. Its expected
length is $pt2^k$. Data processing yields
\[
 I_W(A,B;M\mid Z)\ge pt2^k\log k=2^k(\log k)/t.
\]
Each full input determines the other, so both terms in the internal
cost are zero. In particular a common reference law depending only on
$Z$ cannot give the internal bound by an external divergence argument.
Indeed the mean conditional divergence to such a law equals external
information plus the divergence of the transcript marginal given $Z$
to that reference, averaged over $Z$.
\end{proof}

\paragraph{Why the noise remains private.}
There is also an internal cost to exposing the replacement flags in
$\Pi_t$. To see it, set Bob's symbols to zero. Give Alice one fresh
bit at each tree and level, repeated at all vertices of that level,
with bias $\theta=1/(pT_0)$ toward one. Fix the other data. The
$j$th potential step, numbered from one, is reached with probability
$(1-p\theta)^{j-1}\ge1/4$. If the retention flags were public,
each reached, unaudited, retained Alice message would reveal its fresh
bit. The information chain rule would give a cost at least
\[
 \tfrac14 T_0(1-p)(1-\eta)h_2(\theta)
 \ge \frac{(1-p)(1-\eta)}{4p}\log(pT_0)=\Omega(k/p).
\]
Making a seed available in a communication reduction therefore needs
to be distinguished from revealing private choices in an information
estimate.

\begin{proof}[Proof of Theorem~\ref{thm:limits}, zero error]
In every tree of $f_k$ put the root labels at zero and one, all leaves
at zero and all other labels initially zero. In one tree vary, freely
and separately on the two sides, the labels at level $n-1$ below
root child zero. The selected child is one. Every resulting tree pair
has the witness $J_*=0$ and has no wrong completed leaf, so all pairs
are valid. The address is constantly $0^m$. There are $k^{n-2}$ free
positions on each side, giving a rectangle of names of side
$M_0=k^{k^{n-2}}$.

Choose the names $x,y$ independently uniformly in this rectangle and
choose the addressed cell $U$ uniformly and independently in $G$.
Set the corresponding cell $V=U+e_{(x,y)}$ and fix the other cells
to zero. Denote this prior by $W_0$, with full inputs $A,B$.
The selected cells are individually uniform given both names. Thus
\[
 H(x\mid B,Z)=H(y\mid A,Z)=\log M_0 .
\]
The answer is always one under $W_0$.

Take any globally zero-error protocol and append Bob's answer to its
transcript to get $M'$. The extra internal cost is at most one bit
by private-tape factorization. Since the domain is finite, almost
every public seed gives zero error on every input, with respect to
the remaining private coins. For each such seed, the inputs on which
a fixed accepting transcript has positive probability form a rectangle
by the separate tape constraints. All its pairs must be accepting.

Intersect this rectangle with the local domains just constructed,
allowing the two addressed cells to vary freely. If there were two
distinct row names $x_0,x_1$ and two distinct column names $y_0,y_1$,
choose one corresponding local input for each. Adding the four
equations $U_i+V_j=e_{(x_i,y_j)}$ would give
\[
 0=e_{(x_0,y_0)}+e_{(x_0,y_1)}+e_{(x_1,y_0)}+e_{(x_1,y_1)} ,
\]
impossible for four distinct basis vectors. Global correctness is
used on the crossed inputs, whether or not they are sampled by $W_0$.

Thus for each transcript and seed of positive conditional probability
one of the two names is determined. Which name is determined may vary.
The sum of their conditional entropies given $(M',Z)$ is at most
$\log M_0$, and conditioning each further on the opposite input only
reduces it. By data processing,
\begin{align*}
 \IC_{W_0}^\Int(\Pi)+1
 &\ge I(x;M'\mid B,Z)+I(y;M'\mid A,Z)\\
 &\ge 2\log M_0-\log M_0=k^{n-2}\log k .
\end{align*}
This also works for countably many finite leaves.
\end{proof}

For the variant taking worst prior after minimizing over protocols
with zero distributional error, mix $W_0$ with weight $\xi>0$ of
a full-support law. Such zero error forces global correctness.
For a fixed protocol, conditioning on the mixture indicator in each
direction lower bounds the original information by the weighted
average of the component costs. Indeed the transcript is independent
of the indicator given both inputs and the seed. Hence the bound for
the mixture is at least $(1-\xi)(\log M_0-1)$, and we may let
$\xi\downarrow0$.

In contrast, exchanging all pointers along the exact paths and testing
one cell to constant error gives $R_{1/3}(f_k)=O(mn\log k)$. To relate
this observation to \eqref{eq:fixed}, Suruga's fixed-task result
\cite[Corollaries 8.3--8.4]{SurugaB} identifies the limiting global-error
rate with zero-error internal information. Bob-only output corresponds
to a singleton output alphabet for Alice. In that characterization
the large rectangle rules out these singleton lookups as witnesses
against \eqref{eq:fixed}. The exponential converse there permits an
exponent depending on the task, input law and rate. Neither the
finite-block separation nor the rectangle bound uses this
characterization.

\paragraph{Finite checks.}
The accompanying \texttt{verify\_certificates.py} checks finite cases
of the decision rule, cell and list tests, simulations and boundary
examples by integer and rational arithmetic. The arguments above
establish the general statements independently of those computations.

\paragraph{Scoped Lean 4 certificate.}
The accompanying directory \texttt{lean/} provides a Lean~4.34.1
formalization (66 declarations, zero \texttt{sorry}, zero custom
axioms, checked by \texttt{leanchecker --fresh}) covering the finite
core lemmas of the construction: bilinear $\F$ soundness and
sharpness, the clipped rectangle likelihood ratio and Markov list
truncation, global first-differing-level validation and expectation
conservation identities, exact dyadic first-hit marginals and stage
collision bounds, the pointwise $5k$ budget inequality for all
$r\ge4$, and the zero-error rectangle obstruction. Rao--Sinha
Theorem~1.2, Pinsker's inequality, entropy subadditivity, the BBCR
simulation and the asymptotic limits remain in the manuscript above
and outside Lean; see \texttt{lean/LEAN\_SCOPE.md} for the exact
declaration inventory.

\end{document}